\documentclass[11pt,a4paper,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[width=158mm,height=235mm,centering]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools,microtype}
\usepackage{tikz,booktabs,needspace}
\definecolor{curve}{RGB}{29,79,105}
\newcommand{\stephead}[1]{\par\smallskip\noindent\emph{#1.}\enspace\ignorespaces}
\usepackage[hidelinks,pdfauthor={Ce Shen},
 pdftitle={Rare changes of excursion length and the low-temperature spectrum of a spin chain}]{hyperref}
\theoremstyle{plain}
\newtheorem{thm}{Theorem}[section]

\newtheorem{lem}[thm]{Lemma}
\newtheorem{cor}[thm]{Corollary}
\theoremstyle{remark}
\DeclareMathOperator{\sgn}{sgn}

\newcommand{\R}{\mathbb R}
\newcommand{\Z}{\mathbb Z}
\newcommand{\E}{\mathbb E}

\newcommand{\e}{\mathrm e}

\newcommand{\arx}[1]{\href{https://arxiv.org/abs/#1}{arXiv #1}}

\newcommand{\dd}{\,\mathrm d}

\newcommand{\PP}{\mathcal P}

\newcommand{\Var}{\operatorname{Var}}
\newcommand{\Gap}{\operatorname{gap}}
\newcommand{\pr}{\operatorname{Pr}}
\title[Rare changes of excursion length]{Rare changes of excursion length and the low-temperature spectrum of a spin chain}
\author{Ce Shen}
\address{Beijing Institute of Mathematical Sciences and Applications (BIMSA),
Huairou District, Beijing 101408, China}
\email{shence@bimsa.cn}
\date{December 23, 2026}
\begin{document}
\begin{abstract}
At low temperature, a spin in the chain studied here typically grows for many steps and then drops close to zero. The distance between successive drops can become nearly deterministic. We prove that the relative modulus gap of the transfer operator is asymptotic to $2\pi^2 V/\mu^3$, where $\mu$ and $V$ are the mean and variance of that distance. This holds uniformly as the preferred excursion length moves across the integers, even when $V$ is exponentially small in $\mu$. The key is to center the return operator at the most probable length before estimating the error. Four real integrals then suffice to compute the gap to relative precision. For power-law contacts we determine which length prevails at a tie and give a quartic example in which the normalized gap oscillates along a sequence of exact ties. We also bound the pressure and the excursion probabilities of a specific chain at finite temperatures.
\end{abstract}
\maketitle

\section{How excursion lengths determine the spectral gap}

Consider a chain in which each zero-cost step either multiplies a spin by $1/h>1$ or sends it to zero. The spins lie in $[-1,1]$, so a nonzero spin can grow for only finitely many steps. At positive temperature a reset can leave a small nonzero spin, and growth can begin again. We call the stretch between two successive resets an \emph{excursion}.

Suppose, for intuition, that excursions have length $n$ with probability $1-\varepsilon$ and length $n+1$ with probability $\varepsilon$. Their variance is $\varepsilon(1-\varepsilon)$. Each extra step shifts the position of every subsequent reset by one site. How slowly does the chain lose track of the positions of its resets when these extra steps are rare?

Our answer is a spectral one. Write $\mu$ and $V$ for the mean and variance of the excursion length, observed from a reset. The two leading nonprincipal eigenvalues have arguments asymptotic to $\pm 2\pi/\mu$. Their relative loss in modulus is
\[
                 \Gap\sim\frac{2\pi^2 V}{\mu^3}.
\]
In the two-length example the numerator is $2\pi^2\varepsilon(1-\varepsilon)$. For the actual spin chain we must derive the length law and control the dependence between successive excursions. The difficulty is that $V$ can be exponentially small in $\mu$. Even an exponentially accurate approximation to the return kernel can then have an error larger than the gap.

\subsection{The model}
The bond cost $D$ and the single-site measure $\nu$ are
\[
 D(x,y)=M(x,y)|y|^p\phi(x/y)\quad (y\ne0),\quad D(x,0)=0,\qquad
 \nu(\dd x)=r(x)|x|^{d-1}\dd x .
\]
Here $p>0$. The functions $M$ on the square and $r$ on the interval are positive and Lipschitz, with
\[
 M(-x,-y)=M(x,y),\qquad r(-x)=r(x),\qquad M(x,0)=r(0)=1.
\]
The continuous function $\phi\colon\R\to[0,\infty)$ vanishes only at $h\in(0,1)$. We assume that
\begin{align*}
 \phi(h+z)&\sim A|z|^\rho &&(z\to0),\\
 \phi(u)&=b+O(|u|^{-\eta}) &&(|u|\to\infty),
\end{align*}
where $A,b,\eta>0$, $\rho>1$ and $\kappa=d-p/\rho>0$. We refer to these conditions as the \emph{basic hypotheses}. The first asymptotic describes growth along $x=hy$. The second controls resets with $|y|\ll |x|$.

At zero cost, once a spin reaches zero it stays there. A transition from a nonzero spin to zero can therefore occur at most once on a zero-cost path. Stationarity rules out such a transition at any site. Since indefinite growth is impossible, the only stationary zero-cost law is the all-zero configuration.

\subsection{Pressure, spectrum and resets}
At inverse temperature $\beta$, the original transfer operator has kernel $\exp(-\beta D)$ with respect to $\nu$. Write $\PP$ for the logarithm of its Perron root. Rescale both spins by $R=\beta^{1/p}$ and put $\ell=\log R$.
After rescaling, the operator $T$ on $[-R,R]$ acts by the kernel and measure
\[
 T(x,y)=\exp[-M(x/R,y/R)|y|^p\phi(x/y)],\qquad
 \nu_R(\dd y)=r(y/R)|y|^{d-1}\dd y .
\]
We set $T(x,0)=1$ and use $T$ also for the integral operator on $C([-R,R])$. At each finite $\beta$ the operator is compact and strictly positive. If its Perron root is $\e^P$, the change of variables gives $\PP=P-d\ell$. Rescaling leaves the relative modulus gap unchanged. We write
\[
 \Gap=1-\max_{\lambda\in\operatorname{spec}(T),\,\lambda\ne\e^P}|\lambda|\e^{-P}.
\]
If $\psi>0$ is the right Perron eigenfunction, the stationary chain has transition law
\[
   \e^{-P}T(x,y)\frac{\psi(y)}{\psi(x)}\nu_R(\dd y).
\]
Fix a sufficiently large $K>1$. Declare a reset at site $j$ when
$|x_j|>K|x_{j+1}|$. Write $T=S+Q$, with $S$ the kernel restricted to resets and $Q$ its complement. Conditional on a reset at site zero, let $N$ be the first subsequent reset site. Thus an excursion of length $N=n+1$ starts with a reset and continues for $n$ steps governed by $Q$. In particular, $\mu=\E N$ and $V=\Var N$ refer to this conditional law.

\subsection{From a continuous optimum to four integer lengths}
Each growth step increases the logarithm of the absolute spin by approximately $c=-\log h$. A climb from order one to order $R$ therefore takes about $H=\ell/c$ steps. The finer location of the preferred length involves a logarithmic correction. Set
\[
   a=pc,\qquad m=\frac{\log\ell}{p},\qquad t=\ell-m,
   \qquad w=t-cn.
\]
Longer excursions lie farther to the left on the grid $t-c\Z$. The phase is the position of this grid modulo $c$.

To compare two lengths we must also allow for different final heights. For a terminal spin $y$ put $v=\log(R/|y|)$. A peak at the edge of the box has $v=0$. Two constants encode the cost of reaching that peak and the mass near the growth branch. Define
\begin{align*}
 b_0&=b, & b_i&=\min_{u\in\R}\{\phi(u)+b_{i-1}|u|^p\},\\
 B&=\lim_{i\to\infty} h^{-pi}b_i, &
 C&=h^{d-1}\int_{\R}\e^{-A|z|^\rho}\dd z.
\end{align*}
Section~\ref{sec:separation} proves that $0<B<\infty$ and that the leading log weight, up to a common shift and a factor $H$, is
\[
 F(w,v)=\frac{\kappa w}{2}-\kappa v-cB\e^{p(w-v)}.
\]
First maximize over the height, then over the grid. The maximizing height coordinate and the resulting profile are
\[
 w_0=\frac1p\log\frac{\kappa}{aB},\qquad
 v_w=(w-w_0)_+,\qquad f(w)=F(w,v_w).
\]
The continuous maximum of $f$ occurs at $w_*=w_0-(\log2)/p$. On the grid, we retain the four consecutive coordinates
\[
    \mathcal G_t=(t-c\Z)\cap(w_*-2c,w_*+2c].
\]
The endpoint convention fixes the choice when the grid hits $w_*$. Let $D_2(t)$ be the difference between the largest and second largest sampled values of $f$, counting ties. To see this difference in Figure~\ref{fig:grid}, change variables to $u=p(w-w_0)$. Up to an additive constant, $f(w)=(\kappa/p)\chi(u)$, where
\[
 \chi(u)=\begin{cases}u/2-\e^u,&u\le0,\\-u/2-1,&u\ge0.\end{cases}
\]
The spacing in $u$ is $a$, and the height difference on this scale is $pD_2(t)/\kappa$.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=1.06cm,y=1.85cm,font=\small]
\pgfmathsetmacro{\tiepoint}{ln(0.7/(1-exp(-1.4)))-1.4}
\foreach \offset/\centerpoint/\panel in {0/-1.05/1,7.15/\tiepoint/2}{
 \begin{scope}[xshift=\offset cm]
 \draw[black!55,->] (-3.25,-2.22)--(2.58,-2.22) node[right] {$u$};
 \draw[black!55,->] (-3.25,-2.22)--(-3.25,-0.51) node[above] {$\chi(u)$};
 \draw[curve,thick,samples=80,domain=-3.15:0] plot (\x,{\x/2-exp(\x)}) -- (2.27,-2.135);
 \node[font=\small\bfseries] at (-.3,-.34) {\ifnum\panel=1 One preferred length\else Two lengths tied\fi};
 \foreach \j/\lab in {-1/{N+1},0/{N},1/{N-1},2/{N-2}}{
    \pgfmathsetmacro{\xx}{\centerpoint+1.4*\j}
    \pgfmathsetmacro{\yy}{ifthenelse(\xx<0,\xx/2-exp(\xx),-\xx/2-1)}
    \draw[black!45,densely dashed] (\xx,-2.22)--(\xx,\yy);
    \node[below] at (\xx,-2.22) {$\lab$};
    \draw[draw=curve,fill=white,line width=.8pt] (\xx,\yy) circle[radius=2.15pt];
    \ifnum\j=0 \fill[curve] (\xx,\yy) circle[radius=2.4pt];\fi
    \ifnum\panel=2 \ifnum\j=1 \fill[curve] (\xx,\yy) circle[radius=2.4pt];\fi\fi
 }
 \ifnum\panel=1
    \pgfmathsetmacro{\best}{-.525-exp(-1.05)}
    \draw[black!60,dotted] (-.99,\best)--(1.08,\best) (.41,-1.175)--(1.08,-1.175);
    \draw[<->,thin] (1,\best)--(1,-1.175) node[midway,right] {$\frac{p}{\kappa}D_2$};
 \else
    \draw[black!60,dotted] ({\centerpoint+.08},{\centerpoint/2-exp(\centerpoint)})--++(1.24,0);
 \fi
 \end{scope}
}
\end{tikzpicture}
\caption{The same profile sampled at two phases, with $u=p(w-w_0)$ and grid spacing $a=1.4$. Labels give the excursion lengths. Filled dots maximize the sampled profile. On the left, the height loss to the runner-up determines the exponential rate of the gap. On the right, the leading scores agree and the prefactors decide the odds.}
\label{fig:grid}
\end{figure}

\subsection{Computing the gap}
For each retained length, replace the density on the initial reset by its limiting form and integrate over the remaining $N-1$ bonds. This gives the real weight
\begin{equation}\label{eq:weights}
 W_N=\int_{-R}^R \e^{-b|x|^p}
        (Q^{N-1}\mathbf1)(x)\,\nu_R(\dd x).
\end{equation}
Determine $\widehat P$ from one scalar equation and normalize the four weights by
\[
 \sum_{N:\,t-c(N-1)\in\mathcal G_t} W_N\e^{-N\widehat P}=1,
 \qquad p_N=W_N\e^{-N\widehat P}.
\]
The left side decreases strictly from infinity to zero, so the root is unique. Write $\widehat\mu$ and $\widehat V$ for the mean and variance of this four-point law. For the leading pressure term set
\[
 \Psi(t)=\max_{w\in t-c\Z} f(w),\qquad
 P_0=\frac{\kappa}{2}(\ell+m)+\log C+dc+\Psi(t).
\]
\Needspace{17\baselineskip}
\begin{thm}[Relative gap at every phase]\label{th:main}
Under the basic hypotheses, uniformly in the phase as $\ell\to\infty$,
\[
 \boxed{\displaystyle
   \Gap\sim\frac{2\pi^2\widehat V}{H^3}
        \sim\frac{2\pi^2 V}{\mu^3}.}
\]
For some $\gamma>0$ the pressure and the moments satisfy
\begin{align*}
  P&=P_0+o(1), & P-\widehat P&=O(\e^{-\gamma\ell}),\\
  \mu-\widehat\mu&=O(\widehat V\e^{-\gamma\ell}),&
  V/\widehat V&=1+O(\e^{-\gamma\ell}).
\end{align*}
For each fixed $k\in\Z$ there is a near-peripheral eigenvalue $\lambda_k$ with
\[
 \log(\lambda_k\e^{-P})=\frac{2\pi i k}{\widehat\mu}
  -\frac{2\pi^2k^2\widehat V}{\widehat\mu^3}
  +o(\widehat V/H^3).
\]
The gap equivalent is unchanged if the four $W_N$ are replaced by uniform relative $1+o(1)$ approximations, with the scalar equation solved again. The exponential accuracy of the pressure and mean uses the original weights.
\end{thm}
All four retained lengths equal $H+O(\log\ell)$, so $\widehat\mu\sim\mu\sim H$. The variance requires more care. If $N_0$ is the most probable length and $q=1-p_{N_0}$, then $\widehat V\asymp q$. To compute $\widehat V$ to relative precision we need control of the small probabilities away from $N_0$. The identity
\[
 \widehat V=\sum_{i<j}p_i p_j(i-j)^2
\]
also explains the choice of four lengths. When the two neighbours of $N_0$ have comparable probabilities, either can contribute a positive fraction of the variance.

\subsection{The range of decay exponents}

The estimate of the second-largest weight in Section~\ref{sec:separation}, together with Theorem~\ref{th:main}, gives
\[
 \log\Gap=-H D_2(t)+o(H),\qquad
 \max_t D_2(t)<\kappa c/2 .
\]
Thus a fixed positive loss $D_2(t)$ gives exponential decay in $H$. At a tie, the exponential rate vanishes. The next result describes all intermediate rates.

\begin{cor}[All subsequential gap exponents]\label{co:range}
Let $u_c$ be the unique solution of $\chi(u_c-a)=\chi(u_c+a)$. Then the set of limit points of $-\log\Gap/\log\beta$ is exactly
\[
 \left[0,\ \frac{\kappa}{pa}\{\chi(u_c)-\chi(u_c-a)\}\right].
\]
For the Blaschke example of Section~\ref{sec:finite} the right endpoint is between $0.03238362$ and $0.03238364$. In particular there is no single power of inverse temperature describing the gap.
\end{cor}
\begin{proof}
The maximizing representative traverses the interval between consecutive ties. The two losses to its neighbours are $\chi(u)-\chi(u-a)$ and $\chi(u)-\chi(u+a)$. The former is nonincreasing, the latter nondecreasing by concavity.

Their minimum vanishes at the endpoints and has maximum where they agree. The equality of the two neighbour values requires them to straddle the strict maximum of $\chi$, hence has exactly one solution. The real phase traverses every period as $\ell$ increases, so the full interval follows from Theorem~\ref{th:main} and $\log\beta=aH$. The numerical endpoints use interval bisection of this one-dimensional equation.
\end{proof}

\subsection{Relation to earlier work}
The cubic time scale for nearly periodic motion occurs in Wilmer's local limit theorem for necklace chains \cite{Wil}. For example, in her one-bead chain with adjacent cycle lengths and fixed probabilities $p_0,1-p_0$, the convergence time scale is $(n-p_0)^3/[p_0(1-p_0)]$. In our setting the length distribution is induced by a continuous kernel and can approach a point mass exponentially fast.

The operator renewal formalism has a substantial literature, including \cite{MT}. In low-temperature statistical mechanics, Jansen et al.\ \cite{Jan} use a renewal description for clusters separated by cracks. M\o ller \cite{Mol} studies the top two eigenvalues of low-temperature transfer operators with nondegenerate potential wells. The zero set here contains an expanding branch and a reset branch. The quantity controlling the gap is the small probability of a different return length.

An earlier version of this work, \emph{Competing excursion lengths in a continuous spin chain} (unpublished notes, December 2026), treated quadratic contacts with unique nondegenerate charged minima. Its Theorem~1.3 required both competing probabilities to be bounded below by an inverse power of $H$. Its Theorem~2.1 already gave the quadratic selection rule at a tie.

Here the variance can be exponentially small. We estimate the nonmodal lengths separately and cancel the modal error at zero frequency. Sections~2 and~3 prove the gap estimate without any nondegeneracy condition on the early minima. Section~\ref{sec:power} identifies a transition between two local integral scales and computes its effect on selection for general contact orders. Section~\ref{sec:finite} tests the asymptotics at finite temperatures. All proofs are self-contained with respect to the earlier notes.

\section{Which lengths contribute to the variance?}\label{sec:separation}

We need a lower bound on the probability of a change in length and a smaller upper bound on everything we discard. The two rates will be $\max_t D_2(t)/c$ and $\kappa/2$ on the $\ell$ scale. The strict inequality between them is the reason a relative estimate is possible.

\subsection{The cost of the first steps}
The recursion for $b_i$ minimizes the cost of the first $i$ steps with a fixed endpoint. We will also need a slightly different charge on the initial spin. Write $b_i(b')$ for the recursion started at $b'>0$. Comparison with $h$ restricts all minimizers to $|u|\le h$, gives $b_i\le b'h^{pi}$, and forces all late minimizers to approach $h$. For small $v$, comparison of $A|u-h|^\rho/2$ with $O(v)|u-h|$ gives
\[
 h^p v-O(v^{1+1/(\rho-1)})\le\min_u(\phi(u)+v|u|^p)\le h^p v .
\]
The positive normalized limit $B(b')$ therefore exists, is continuous in $b'>0$, and the normalized error is $O(\e^{-ai/(\rho-1)})$ locally uniformly. Also $B(v)/v\to1$ at zero.

\subsection{Excursion weights at a fixed endpoint}
Denote by $I_n(y;b')$ the density with respect to $\nu_R$ obtained by starting with $\e^{-b'|x|^p}$ and applying the transpose of $Q$ $n$ times. Write $Y=|y|/R=\e^{-v}$ and $w=t-cn$.
In particular,
\[
 W_{n+1}=\int_{-R}^R I_n(y;b)\,\nu_R(\dd y).
\]
The factor $r(y/R)|y|^d$ below comes from changing the endpoint variable to $v$ on either half of the interval.
\begin{lem}[Logarithmic weight and tail bounds]\label{le:log}
For $P'=P_0+o(1)$ and bounded $w,v$ with $v\ge0$,
\[
 \log\left(\e^{-(n+1)P'} I_n(y;b')\,r(y/R)|y|^d\right)
 =H\{F_{b'}(w,v)-\Psi(t)\}+o(H),
\]
where $F_{b'}$ uses $B(b')$. The error is uniform for $b'$ near $b$.

For every $\epsilon>0$ a sufficiently large fixed compact range of $(w,v)$ leaves total normalized mass at most $\exp[-(\kappa/2-\epsilon)\ell]$ outside. The same bound holds for $|y|<R^{1/2}$, independently of fixed $K$ in the exponent. These bounds allow fixed polynomial length weights and the extra factor $\exp(C_0 N/H^3)$ for fixed $C_0$. The spectral radius of $Q$ is bounded independently of $R$.
\end{lem}
\begin{proof}
We first bound all lengths at once. On a compact range we then match the upper and lower exponential rates.

\stephead{A bound for every length}
Write $\sigma=p/\rho$. For constants independent of $n$ and $R$ we claim
\begin{equation}\label{eq:coarse}
 I_n(y;b')\le C_1^{n+1}\exp(-c_1h^{pn}|y|^p)
 \prod_{j=0}^{n-1}(D_1+h^{\sigma j}|y|^\sigma)^{\kappa/\sigma}.
\end{equation}
A fixed fraction of the total cost gives the exponential in \eqref{eq:coarse}, by $\inf M>0$ and the minimum recursion. The product in that bound measures how the integration volume grows along an excursion. For a bond with cost $E$ on the cone,
$\big||x|^\sigma-h^\sigma|y|^\sigma\big|\le C_2 E^{1/\rho}$
by homogeneity of the unperturbed cost and the contact estimate. The sum of discrepancies from the geometric heights in this power coordinate is thus at most $C_3\sum E_i^{1/\rho}$. The log ratio of actual to geometric volume products is bounded by $C_4\sum E_i^{1/\rho}/D_1$. Absorb this in another fraction of the cost plus $O(n)$.

Backward conditional integrals of the remaining kernel have mass at most $C_5(D_1+|y|^\sigma)^{\kappa/\sigma}$ by changing variables $x=uy$ and scaling at $h$. Normalize them to probability kernels to apply the pathwise product bound.

Without an initial charge the same proof omits the exponential in \eqref{eq:coarse}. At fixed $R$ the product is bounded by a constant depending on $R$ times $D_1^{n\kappa/\sigma}$. In particular, without the initial charge, $\int Q^n\mathbf1\dd\nu_R\le C_R C_6^n$ with $C_6$ independent of $R$. Since the kernel is bounded by one, the same bound holds for $\|Q^{n+1}\|_\infty$, proving the assertion about the spectral radius.

\stephead{Discarding the tails}
For $|y|<1$ the log mass is at most $N(O(1)-P')$. For $|y|\ge1$ put $z=\log|y|$ and $u=z-cn$. Summing the positive parts of $z-cj$ in \eqref{eq:coarse} bounds the log density per $\dd z$ by
\[
 O(n+1)+dz-NP'-c_1\e^{pu}+
 \begin{cases}
 \kappa n(z+u+c)/2,&u\ge0,\\
 \kappa z^2/(2c),&u<0 .
 \end{cases}
\]
If $u<0$, the inequalities $z^2/c\le nz$ and $dz\le dcn$ leave
$-P'-\kappa nm/2+O(n+1)$, which is summable with the stated exponent.
If $u>3m$, the term $-c_1\e^{pu}$ dominates.

It remains to consider $0\le u\le 3m$. For $n\le H/2$ use $z\le cn+3m$ to obtain
\[
  -P'-\kappa n\ell/4+O((n+1)\log\ell).
\]
For $H/2\le n\le H$, the bound divided by $N$ is at most
\[
 C_6+\kappa(U-v)/2-c_2\e^{pU},\qquad U=u-m=w-v.
\]
This expression tends to $-\infty$ as $|U|+v\to\infty$. In particular, $|y|<R^{1/2}$ forces $v>\ell/2$. The remaining sums and integrals contribute only polynomial factors. Starting with a smaller $\epsilon$ absorbs those factors and gives the claimed tail bounds.

\stephead{Localization on compact ranges}
Fix bounded $w,v$. By \eqref{eq:coarse} with a further fraction of the costs reserved, paths whose sum of unperturbed costs including the initial charge exceeds $\ell^3$ are negligible even on the exponential scale under consideration. On all other paths the power-coordinate inequality gives at backward time $j$
\[
 |x_{n-j}|^\sigma=h^{\sigma j}|y|^\sigma+O(\ell^{3/\rho}).
\]
Hence except on a fixed number of terminal bonds $M,r$ differ from one by at most any prescribed small $\delta$, and at any fixed initial segment the difference is exponentially small.

\stephead{Upper bound on the compact range}
Reserve $1-\delta$ of the initial charge and of the first $k$ chronological bond costs, and a small fixed fraction $\delta$ of the subsequent ones. Using $M=1+o(1)$ on the initial segment and $s=\delta\min(1,\inf M)$ on the rest, the reserved cost is at least
\[
 s\, b_{n-k}\big((1-2\delta)b_k(b')/s\big)|y|^p
 \ge (B(b')-o_{\delta\downarrow0}(1))h^{pn}|y|^p
\]
by taking $k$ sufficiently large after fixing $\delta$.

Use another small fraction, less than $\delta/2$, for distortion as in \eqref{eq:coarse}, increasing $D_1$ to make the per-step log loss at most $\delta$. For the remaining integrations the conditional bound has constant $C+o_{\delta\downarrow0}(1)$ except on finitely many steps. Indeed for coefficient $s'$ near one the unperturbed row integral divided by $|y|^\kappa$ tends to $C(s')^{-1/\rho}$ by the contact asymptotic and dominated convergence. Enlarge $D_1$ for bounded heights. The replacements by constant fractions on the restricted paths are pointwise, after which one can integrate over the whole cone. The added $D_1$ in the geometric product has total log cost $o(n)$ since $h^n |y|\asymp\ell^{1/p}$.

\stephead{Matching lower bound}
Integrate the last $n-k$ predecessors on
$x=hy+|y|^{1-\sigma}s'$, $|s'|\le J$ at each current height $y$, using symmetry. The power coordinates differ from geometric ones by $O_J(1)$ and all spins stay inside the box. Take $J$ large to obtain conditional masses at least $(C-\epsilon)|y|^\kappa$ except on finitely many terminal steps where a fixed smaller positive constant suffices.

For the initial $k$ steps use small relative neighbourhoods of any minimizing ratios in $[-h,h]$ with the endpoint fixed. These have positive volume in the normalized coordinates even for zero minimizers, by taking positive-measure sets of nonzero ratios near them. Their total cost is at most $(B(b')+\epsilon)h^{pn}|y|^p$ by first choosing $k$ large. Their log volume and missing geometric factors cost $O_{k,\epsilon}(\log\ell)$. The estimates can be made uniform in $b'$ by compactness.

Combining the bounds yields
\[
 \log I_n=n\log C+\kappa(n\log|y|-cn(n-1)/2)
       -B(b')h^{pn}|y|^p+o(H).
\]
Insertion of $n=(\ell-m-w)/c$ gives the lemma.
\end{proof}

\subsection{Why four lengths suffice}
The function $f$ is strictly increasing up to $w_*$ and then strictly decreasing. Its derivative is $\kappa/2-pcB\e^{pw}$ up to $w_0$, then $-\kappa/2$. Consequently the largest and second largest values occur in $\mathcal G_t$, and every excluded value is below the second by a uniform positive amount. For the latter assertion compare each excluded point with its two predecessors on the same side moving towards $w_*$, and use compactness including both possible endpoint choices.

If $w$ is a maximizing point, the point $w-c$ gives
\[
 D_2(t)\le f(w)-f(w-c)<\kappa c/2 .
\]
The second inequality is uniform since these intervals stay in a compact set on which $\sup f'<\kappa/2$. This strict margin is the key to treating exponentially rare lengths.

In the sequel write $g=\max_t D_2(t)/c$ and choose $\delta>0$ so $g+10\delta<\kappa/2$. Lemma~\ref{le:log}, integration in $v$ and the scalar equation imply $\widehat P=P_0+o(1)$ (test $P_0\pm\epsilon$), and
\[
 \log p_N=H(f(w)-\Psi(t))+o(H).
\]
For the test at constant shifts, multiply the compact weights by $\e^{\mp N\epsilon}$.
Choose $N_0$ to maximize $p_N$ and set $q=1-p_{N_0}$. The estimates we will use in the spectral argument are
\begin{equation}\label{eq:rare}
 q\ge\e^{-(g+\delta)\ell},\qquad
 \widehat V\asymp q,\qquad
 \max_N p_Np_{N+1}\gtrsim q .
\end{equation}
Indeed, the second largest weight gives $\log q=-HD_2(t)+o(H)$.
Since $p_{N_0}\ge1/4$ and the support has diameter three, the pairwise formula for the variance gives the middle estimate.

For the last estimate, $N_0$ must correspond to one of the two grid points bracketing $w_*$ for large $\ell$. Any point at least two steps away has an intervening neighbour with a uniformly higher value of $f$. Hence a fixed fraction of $q$ lies next to $N_0$, even along phases approaching a tie.

\section{Centering the return operator}\label{sec:gap}
We now pass from the four scalar weights to eigenvalues of $T$. The argument has two parts. First we compare the exact return kernel with a kernel whose rows are identical. Then we center the comparison at $N_0$. Only the second step gives an error proportional to the rare probability $q$ in \eqref{eq:rare}.

\subsection{Returns between high peaks}
Call the spin immediately before a reset a \emph{peak}. Separate high and low peaks by
\[
 A_R=\{|x|\ge R^{1/2}\},\qquad B_R=A_R^c.
\]
From a reset site the next reset site is reached by one $S$ bond followed by $N-1$ consecutive $Q$ bonds. On bounded measurable functions the generating operator for these paths is
\[
 \mathcal R(s)=\sum_{N\ge1}\e^{-Ns}S Q^{N-1}=S(\e^s-Q)^{-1}.
\]
Here $s$ can be complex with $\Re s=\widehat P+o(1)$ by Lemma~\ref{le:log}. Operator blocks are indexed by initial and final sets. For $\Re s$ within $O(H^{-3})$ of $\widehat P$, Lemma~\ref{le:rows} below ensures invertibility of $1-\mathcal R_{BB}$. The first return from $A_R$ to $A_R$ through any number of low peaks has kernel
\[
 \mathcal B(s)=\mathcal R_{AA}+\mathcal R_{AB}
  (1-\mathcal R_{BB})^{-1}\mathcal R_{BA}.
\]
Its coefficients in $\e^{-s}$ are nonnegative and indexed by total elapsed length. A complex number $\e^s$ in this narrower range is an eigenvalue of $T$ exactly when $\mathcal B(s)$ has eigenvalue one.

Indeed the transformation $u=S\psi$, $\psi=(\e^s-Q)^{-1}u$ reduces the problem to $\mathcal R(s)u=u$. We then eliminate the low block. The reconstructed eigenfunction is continuous by the original equation.

\begin{lem}[Errors in the return rows]\label{le:rows}
At $s=\widehat P$ the following row estimates hold for some $\gamma>0$, which may decrease at subsequent uses. Norms of signed measures are total variation norms.
\begin{enumerate}
\item For any high start, the direct return of each length differs from its ideal row (initial density $\e^{-b|x|^p}$ instead of $S(x_{\rm old},x)$) by a relative $O(\e^{-\gamma\ell})$ on $|x|^p\le\ell^3$, plus a total superexponentially small tail.
\item The total of all low-terminal rows from any start is $\le\e^{-(g+7\delta)\ell}$, and all rows have mass $\le\e^{\delta\ell}$. The same estimates hold for fixed polynomial length weights and an extra factor $\e^{C_0 N/H^3}$.
\item From every high start the total outside the four lengths, and that of all returns through a low peak, are $O(q\e^{-\gamma\ell})$, with the same allowed weights.
\end{enumerate}
\end{lem}
\begin{proof}
On an initial reset from a high start into $|x|^p\le\ell^3$ the cone condition is automatic, and the change of exponent from $b|x|^p$ is exponentially small by the two tail limits and $M(x,0)=1$.

For any starting point the reset is bounded above by $\e^{-b'|x|^p}$ with $b'<b$ arbitrarily close to $b$ by choosing $K$ sufficiently large. Lemma~\ref{le:log} gives the low-terminal estimate. For all terminals the maximum of the changed $F$ differs from $\Psi$ uniformly by arbitrarily little by continuity of $B(b')$ and coercivity. Thus take $b'$ close enough before fixing $K$. Decrease $b'$ a little further for the reset tail to gain $\exp(-c_3\ell^3)$.

Outside the four lengths the compact comparison with the second value and the tail bounds prove the claim from high starts. Paths through a low peak have at least one low-terminal factor and at most one final factor of size $\e^{\delta\ell}$. The geometric series gives the assertion even with polynomial weights, using $(\sum N_j)^k\le l^{k}\sum N_j^k$ for $l$ constituent lengths. A bound on integrated absolute kernel mass, uniform in the starting point, is intended throughout.
\end{proof}

\subsection{Locating the Perron root}
At $\widehat P$ the high return row sums are $1+O(\e^{-\gamma\ell})$. Testing at $\widehat P\pm\e^{-\gamma\ell/2}$ places them strictly on opposite sides of one since every term has positive length.

To compare with $P$, use the positive Perron function $\psi$ of $T$ and $u=S\psi$. For real $s<P$ in this range $\mathcal R(s)u\ge u$ by the positive resolvent, and the reverse holds for $s>P$. Indeed, writing $r_T=\e^P$ and $\xi=\e^s$, we have
\[
 \mathcal R(s)u-u=(r_T-\xi)S(\xi-Q)^{-1}\psi .
\]
The inverse of $1-\mathcal R_{BB}$ is positive, so elimination preserves these inequalities. Test at a maximum or a positive minimum of $u$ on $A_R$, respectively. This proves the exponential pressure bound without assuming the location of $P$ in advance.

\subsection{Two levels of accuracy for the return law}
Normalize $u$ by $\max_{A_R}u=1$. At $P$ the low equation gives $\sup_{B_R}u\le2\e^{\delta\ell}$. The high rows all differ from one another by exponentially little in total variation by Lemma~\ref{le:rows}. Hence $u=1+O(\e^{-\gamma\ell})$ on $A_R$.

Let $B_N$ be the coefficients of $\mathcal B(P)$ including $\e^{-NP}$, conjugated by multiplying the kernel by $u(y)/u(x)$. Then $B_*=\sum B_N$ is stochastic.

Let $\pi_N$ be the ideal terminal law at length $N$ restricted and renormalized to $A_R$ (choose any probability if necessary), and put $L_N=\mathbf1\otimes p_N\pi_N$ on retained lengths, zero otherwise. The first estimate below controls the whole kernel. The second controls all lengths except the most probable one and gains a factor $q$. For $j=0,1,\ldots$ we have
\begin{align}
 \|B_*-{\textstyle\sum}L_N\|&=O(\e^{-\gamma\ell}),\label{eq:row}\\
 \left\|\sum_{N\ne N_0}(1+N)^j\e^{C_0N/H^3}|B_N-L_N|\right\|
 &=O(q\e^{-\gamma\ell}).\label{eq:center}
\end{align}
Here absolute values mean row variation measures. In fact the retained direct errors are relative to each $p_N$ up to the sum of the low-terminal and discarded tails. The pressure displacement times a retained length is exponentially small. This proves \eqref{eq:center} by summing over the nonmodal lengths. Centering is crucial because the first estimate alone need not be $o(q)$.

\stephead{The distance between successive resets}
So far we have counted returns to a high peak. To recover the law between arbitrary consecutive resets, let $w_R$ be the left Perron measure of total mass one. It satisfies $w_R\mathcal R(P)=w_R$, so $w_R(B_R)\le\e^{-(g+6\delta)\ell}$. Here the right eigenfunction has the normalization already chosen. The stationary measure is proportional to $\psi\,w_R$, and the probability of a reset given $x$ is $\e^{-P}u(x)/\psi(x)$. The starting distribution conditioned on a reset is proportional to $u\,w_R$. The next reset length and endpoint given this start have kernel
\[
 \e^{-NP}\frac{u(y)}{u(x)}S Q^{N-1}(x,\dd y).
\]
This follows by multiplying the transition probabilities up to and including the next reset event, excluding its destination. This formula is used only where $u(x)>0$. The denominator cancels on averaging.

Low starts thus cost at most $O(q\e^{-\gamma\ell})$ even with the two factors $\sup u$ and the row mass bound. Low terminals have the same negligible bound. The remaining weights satisfy \eqref{eq:center}, with normalization $1+O(\e^{-\gamma\ell})$. In particular,
\[
 \sum_{j\ne N_0}(1+j)^2|\Pr(N=j\mid\text{reset})-p_j|=O(q\e^{-\gamma\ell}),
\]
where $p_N$ is extended by zero. Taking the first and second moments about $N_0$ gives the theorem's estimates for $\mu,V$.

\subsection{The cancellation at the most probable length}
The eigenvalue equation involves the transform $\sum_N\e^{-Nz}B_N$. Factor out $\e^{-N_0z}$ before making the rank-one approximation. The term with the largest weight then becomes independent of $z$.
Let $\lambda=\e^{P+z}$ with $|\Im z|\le\pi$ and $|\Re z|\le C_0 q/H^3$. Define
\[
 L(z)=\sum \e^{-z(N-N_0)} L_N=\mathbf1\otimes \alpha_z,\qquad
 E(z)=\sum \e^{-z(N-N_0)}(B_N-L_N).
\]
The series are analytic locally and $\|E(z)\|=O(\e^{-\gamma\ell})$. Indeed, removing the phases in the nonmodal error costs at most twice the variation in \eqref{eq:center}, and \eqref{eq:row} controls the sum at zero.

The total mass of each row is one for both the exact and approximate kernels at $z=0$. Since $E(0)\mathbf1=0$ and the modal term is constant,
\[
 E(z)\mathbf1=\sum_{N\ne N_0}(\e^{-z(N-N_0)}-1)(B_N-L_N)\mathbf1.
\]
Thus \eqref{eq:center} gives
\[
 \|E(z)\mathbf1\|\le C q\e^{-\gamma\ell}\min(1,|z|).
\]
This is where the factor $q$ enters the spectral estimate.

The transformed operator is $\e^{-N_0z}(\mathbf1\otimes\alpha_z+E(z))$. The operator $1-\e^{-N_0z}E(z)$ is invertible by the norm bound on $E(z)$. Applying its inverse leaves a rank-one equation. Its scalar form is
\begin{equation}\label{eq:scalar}
 1=\e^{-N_0z}\alpha_z[(1-\e^{-N_0z}E(z))^{-1}\mathbf1]
   =\sum p_N\e^{-Nz}+O(q\e^{-\gamma\ell}\min(1,|z|)).
\end{equation}
In particular the error is $o(q/H^j)$ for every fixed $j$. The variable $z$ has been measured from the \emph{true} Perron root. Replacing that root by an approximate one before centering would lose the cancellation.

\subsection{Locating the eigenvalues near the spectral circle}
At a root of \eqref{eq:scalar}, removing the real part of $z$ from the transform costs $O(q/H^2)$ because the four lengths are $O(H)$. Put $\theta=\Im z$. The identity
\[
 1-\Big|\sum_N p_N\e^{-iN\theta}\Big|^2
 =2\sum_{M<N}p_Mp_N\bigl(1-\cos((N-M)\theta)\bigr)
\]
has nonnegative summands. Keeping just the adjacent pair from \eqref{eq:rare} gives $1-\cos\theta=O(H^{-2})$. Thus $z=O(H^{-1})$.

\stephead{Expansion at small angles}
The four-point law has third absolute centered moment $O(q)$, so its transform is
\[
 \e^{-\widehat\mu z}\big(1+\widehat V z^2/2+O(q|z|^3)\big).
\]
Taking the local logarithm in \eqref{eq:scalar} first gives $\widehat\mu z=2\pi i k+O(q/H^2)$ for bounded integers $k$, and substitution yields the displayed eigenvalue locations to $O(q/H^4)$.

\stephead{Existence and ordering of the roots}
Conversely, use circles of radius $qH^{-7/2}$ about those two-term locations, with $C_0$ large for each fixed $k$. The linear variation of order $qH^{-5/2}$ dominates the $O(q/H^3)$ error in the analytic equation. Rouché's theorem gives a unique zero in each circle. Only the Perron zero occurs for $k=0$, and $k=\pm1$ give the smallest nonzero modulus loss. Compactness accounts for the rest of the spectrum.

\stephead{Stability under relative errors}
A relative $1+o(1)$ change of all four unnormalized weights changes $\widehat P$ by $o(1/H)$ and the normalized weights relatively by $o(1)$. Use $\Var N=\sum_{i<j}p_i p_j(i-j)^2$ to obtain the last assertion of Theorem~\ref{th:main}.

\section{A classification for finite-order contacts}\label{sec:power}
Theorem~\ref{th:main} reduces the spectral problem to four real integrals. We now evaluate each integral with a relative error tending to zero. This precision matters most at a tie, where the leading exponential weights agree.

There are two sources of corrections. In the first few steps, several minimizing paths may compete. Later, the minimizing ratio approaches $h$, and its displacement from $h$ can be comparable to the width of the peak in the integral. Lemmas~\ref{le:head} and~\ref{le:transition} treat these effects separately. Theorem~\ref{th:weights} combines them.

We impose two additional hypotheses.
\begin{enumerate}
\item Near $h$, $\phi(h+x)=A|x|^\rho+O(|x|^{\rho+\eta_0})$ for some $\eta_0>0$, with the corresponding differentiated bounds of orders one and two off zero.
\item For the finitely many early indices $1\le i\le k$ the nonnegative functions
$g_i(u)=\phi(u)+b_{i-1}|u|^p-b_i$
have finitely many zeros. At each zero $z$ they satisfy $g_i(z+x)\sim A_z|x|^{s_z}$, with $A_z,s_z>0$. One-sided data may differ if each side is counted separately.
\end{enumerate}
Here $k$ is chosen large enough that for $i>k$ there is a unique minimizing ratio $u_i>0$ near $h$ as proved below. Early contacts may be negative or zero. Their orders are those of the \emph{charged} cost $g_i$.

\subsection{The first steps and competing minima}
The quantity $g_i(z)$ is the excess cost of using ratio $z$ at step $i$ after minimizing over the earlier steps. For a fixed terminal spin $x$, write $T=|x|^p$ in the scalar integrals of this section. The recursion below keeps the dependence on the previous height through the argument $T|z|^p$.
Define $U_0(T)=1$ and
\begin{equation}\label{eq:head}
 U_i(T)=\int_{-K}^K |z|^{id-1}\e^{-Tg_i(z)}U_{i-1}(T|z|^p)\dd z .
\end{equation}
For the homogeneous cone this is the exact initial block with terminal spin $x$ after removing $\e^{-b_i T}|x|^{id}$, $T=|x|^p$, provided the box does not cut it off.

\begin{lem}[Competing minima]\label{le:head}
Write $U_i(T)\sim D_iT^{-\alpha_i}$ as $T\to\infty$, starting with $(D_0,\alpha_0)=(1,0)$. For a side of a zero $z$ with order $s$ and coefficient $A'$, put
\[
 I(s,A',q)=\int_0^\infty t^{q-1}\exp(-A't^s)\dd t .
\]
The candidate exponent and constant for that side are
\[
 \begin{cases}
 (\alpha_{i-1}+1/s,\ D_{i-1}|z|^{id-1-p\alpha_{i-1}} I(s,A',1)), &z\ne0,\\
 (d/s,\ I(s,A',d)), &z=0\quad(i=1).
 \end{cases}
\]
Take the smallest candidate exponent and sum the corresponding constants.
\end{lem}
\begin{proof}
The zero case is possible only at the first step. In fact
\[
 b_i\le h^p b_{i-1}< b_{i-1},\qquad b_1\le\phi(0),
\]
so $g_i(0)>0$ for $i\ge2$. For $i=1$ we have $U_0=1$, and scaling the distance from zero by $T^{-1/s}$ gives the second line. Away from zero the induction hypothesis applies uniformly in a fixed neighbourhood of each minimizer, since $T|z|^p$ then tends uniformly to infinity. The same one-sided scaling gives the first line by dominated convergence, with exponential majorant $\exp(-A't^s/2)$ up to a fixed factor. The functions $U_i$ are bounded by induction in \eqref{eq:head}, so the complement of these neighbourhoods is exponentially small. Positivity gives the tie rule.
\end{proof}

\subsection{From a displaced minimum to the power-law contact}
In the later steps let $\delta_i=h-u_i$. When $T\delta_i^\rho$ is large, the integral concentrates in a small neighbourhood of $u_i$ and has a Gaussian leading term. When $T\delta_i^\rho$ is small, the width of the peak exceeds the displacement and the power law at $h$ controls the integral. A single function $\Phi$ describes both regimes.

The displacement decays at rate $\lambda$ and the two powers of $T$ differ by $\gamma_\rho$. More precisely, set
\[
 \lambda=\frac{a}{\rho-1},\qquad \gamma_\rho=\frac1\rho-\frac12,\qquad
 d_0=\left(\frac{p h^{p-1} B\e^a}{\rho A}\right)^{1/(\rho-1)},
 \quad D_0'=A d_0^\rho .
\]
Here $\lambda$ denotes a scale parameter. To measure the effect of the displacement, normalize by the integral for a pure power and define
\begin{align*}
 J_\rho&=\int_\R \e^{-|z|^\rho}\dd z,\quad
 G_\rho(z)=|z|^\rho+\rho z+\rho-1,\\
 \Phi(s)&=s^{1/\rho}J_\rho^{-1}\int_\R \e^{-sG_\rho(z)}\dd z,\qquad
 c_\rho=J_\rho^{-1}\sqrt{\frac{2\pi}{\rho(\rho-1)}},\\
 \Pi(X)&=\prod_{i\ge1}\Phi(D_0' X\e^{-\lambda i}).
\end{align*}
For $\rho=2$ we have $G_2(z)=(z+1)^2$, so translation gives $\Phi\equiv1$. For general $\rho$, the factors in $\Pi(X)$ change regime near $i=\log(D_0'X)/\lambda$. The cumulative correction is
\begin{equation}\label{eq:prod}
 \log\Pi(X)=
 \frac{\gamma_\rho}{2\lambda}u^2+
 \left(\frac{\log c_\rho}{\lambda}-\frac{\gamma_\rho}{2}\right)u
 +\mathcal L(u)+o(1),\qquad u=\log(D_0'X),
\end{equation}
where $\mathcal L$ is continuous and $\lambda$-periodic, possibly constant.

\stephead{Origin of the squared logarithm}
For some $\epsilon_1>0$, the two limiting forms are
\[
 \Phi(s)=
 \begin{cases}
 1+O(s^{\epsilon_1}),&s\downarrow0,\\
 c_\rho s^{\gamma_\rho}(1+O(s^{-\epsilon_1})),&s\to\infty.
 \end{cases}
\]
The first follows by scaling $s^{1/\rho}z$. For the second, expand at the nondegenerate minimum $-1$ on $|z+1|\le s^{-2/5}$. The positive gap away from that minimum and growth at infinity control the remaining integral.

Set $L(u)=\log\Pi(\e^u/D_0')$. Shifting the index gives
\[
 L(u+\lambda)-L(u)=\log\Phi(\e^u)
   =\gamma_\rho u+\log c_\rho+O(\e^{-\epsilon_1 u})
   \qquad(u\to\infty).
\]
The quadratic polynomial in \eqref{eq:prod} has exactly the displayed affine difference. After subtracting it, the differences are summable uniformly over $u$ modulo $\lambda$. This proves \eqref{eq:prod} and continuity of the periodic remainder.

\stephead{Comparison with the actual integrals}
For $i>k$ let $s_i=\prod_{j>i}(u_j/h)$, also defining $s_k$ by this formula. Put
\[
 R_i(T)=\frac{T^{1/\rho}}{C}\int_{-K}^K |z|^{d-1}\e^{-Tg_i(z)}\dd z,\qquad
 T_i^*=X\e^{ai}s_i^p .
\]
\begin{lem}[Uniform comparison across the two regimes]\label{le:transition}
The minimizers for $i>k$ satisfy
$h-u_i=d_0\e^{-\lambda i}(1+O(\e^{-\epsilon_2 i}))$ for some $\epsilon_2>0$. Further, uniformly for $X\ge1$,
\[
 \left|\log\frac{R_i(T_i^*)}{\Phi(D_0'X\e^{-\lambda i})}\right|
 \le C_7\e^{-\epsilon_3 i},\qquad
 |\partial_{\log T}\log R_i(T)|\le C_8\quad(T\ge1).
\]
For each fixed $i>k$ the ratio in this display tends as $X\to\infty$ to
\[
 B_i'=\frac{u_i^{d-1}\sqrt{2\pi/g_i''(u_i)}}{C c_\rho}
 \left(\frac{\e^{ai}s_i^p}{D_0'\e^{-\lambda i}}\right)^{\gamma_\rho}.
\]
\end{lem}
\begin{proof}
A minimizer lies near $h$, to its left by the critical equation. Writing $\delta_i=h-u_i$, that equation gives $\rho A\delta_i^{\rho-1}(1+O(\delta_i^{\eta_0}))=p b_{i-1}u_i^{p-1}$. The quotient $-\phi'(u)/(pu^{p-1})$ is strictly decreasing there by the second derivative bound. This proves uniqueness, the expansion and positive curvature.

For $z$ in a fixed small neighbourhood of $h$, let $L_i=\delta_i+|z-u_i|$. Uniformly as $i$ grows, we have
\begin{align}
 g_i(z)&=A\delta_i^\rho G_\rho((z-h)/\delta_i)(1+O(L_i^\epsilon)),\label{eq:taylor}\\
 g_i(z)&\asymp |z-u_i|^2 L_i^{\rho-2}.\nonumber
\end{align}
Subtract the value and tangent at $u_i$ from each term. The pure power remainder is comparable to the second line by scaling. If $|z-u_i|\le\delta_i/2$ integrate the second derivative errors. Otherwise the error in the power is $O(L_i^{\rho+\eta_0})$ by its value and slope bounds. The smooth charge contributes $O(\delta_i^{\rho-1}|z-u_i|^2)$, of relative order $O(L_i)$ also for $\rho<2$. This proves the comparison with $\epsilon=\min(1,\eta_0)$.

\stephead{Width of the peak}
A level set of the second line at height $1/T$ has width comparable to the unique $d_T>0$ solving $T d_T^2(\delta_i+d_T)^{\rho-2}=1$. Doubling the distance multiplies the expression by at least $2^{\min(2,\rho)}$. Dyadic integration thus bounds both the mass and its first cost moment (integrand multiplied by $Tg_i$) by $O(d_T)$, with mass at least a constant times $d_T$. The part away from $h$ is exponentially small for large $T$, even when the density is singular at zero. This proves the derivative bound and, by the identical argument around $-1$ or scaling at zero, bounded logarithmic derivative of $\Phi$.

\stephead{Uniform relative error}
Choose $0<\tau<1/\max(2,\rho)$. Restrict the integral to $|z-u_i|\le T^{-\tau}$. The relative tail is bounded by a polynomial times $\exp(-c_4 T^{1-\tau\max(2,\rho)})$. On this interval replace the density by $h^{d-1}$ and the cost by the first term of \eqref{eq:taylor}, squeezing the coefficient by $1\pm O((\delta_i+T^{-\tau})^\epsilon)$. The bounded log derivative controls the resulting relative error. The integral for the pure power is exactly $\Phi(A T\delta_i^\rho)$ after normalization and extension to the line, with the same tail estimate. Substitution of $T_i^*$ proves the uniform estimate. The fixed-index limit follows by ordinary quadratic scaling at $u_i$.
\end{proof}

\subsection{The four block weights}
Two factors enter the answer. The first records how the density and the interaction vary near a peak of relative height $Y$. The second collects the corrections along the growing part of the excursion. With $s=k/2-\alpha_k$ they are
\[
 L_0(Y)=\prod_{j\ge0}\frac{r(h^jY)}{M(h^{j+1}Y,h^jY)^{1/\rho}},
 \qquad
 \mathcal A(X)=D_*X^s\Pi(X)\quad(X>1).
\]
The constant $D_*$ is independent of the length and terminal height. Its value is
\[
 D_*=\frac{D_k(\e^{ak}s_k^p)^{k/\rho-\alpha_k}}
 {C^k h^{\kappa k(k-1)/2}\prod_{j=1}^k[c_\rho(D_0'\e^{-\lambda j})^{\gamma_\rho}]}
 \prod_{i>k}\left[B_i'(u_i/h)^{(i-1)\kappa}\right].
\]
The products converge to positive values by Lemma~\ref{le:transition} and Lipschitz continuity. Empty products equal one.

\Needspace{18\baselineskip}
\begin{thm}[Relative block formula]\label{th:weights}
For a retained coordinate $w$ put $n=H-(m+w)/c$, $N=n+1$ and $X=\ell\e^{p(w-v)}$. Define
\begin{align*}
 G(w,v)={}&\frac{m+w}{c}\big(dc-\kappa c/2+\Psi(t)-\kappa w/2+\kappa v\big)\\
 &{}-\kappa m/2-\log C-dc-\Psi(t)-dv .
\end{align*}
For any sufficiently large fixed $V_0$,
\begin{equation}\label{eq:J}
 W_N\e^{-NP_0}\sim J_w=
 2\int_0^{V_0}\mathcal A(X)L_0(\e^{-v})
 \exp\{H(F(w,v)-\Psi(t))+G(w,v)\}\dd v
\end{equation}
uniformly over all four lengths, including the rare ones. Thus, with all sums over $\mathcal G_t$,
\begin{align*}
 P&=P_0+\frac1H\log\sum_w J_w+o(H^{-1}),\\
 \Gap&\sim\frac{2\pi^2}{H^3}
 \frac{\sum_{w<w'}J_wJ_{w'}((w-w')/c)^2}{(\sum_w J_w)^2}.
\end{align*}
\end{thm}
\begin{proof}
For a retained $n=H+O(\log\ell)$ the large-$v$ bound in Lemma~\ref{le:log} may be made smaller than $\e^{-C_9\ell}$ for any prescribed $C_9$, by taking $V_0$ large. Indeed $u<0$ gives a loss of order $n\log\ell$ and $|y|<1$ a loss of order $n\ell$. Thus it suffices to work with bounded $w,v$.

\stephead{The action in ratio coordinates}
Write $z_i=x_{i-1}/x_i$, $T_i=|x_i|^p$ and $x_n=y$. The homogeneous action telescopes by the definition of $g_i$.
\[
 bT_0+\sum_{i=1}^n T_i\phi(z_i)
 =b_n|y|^p+\sum_{i=1}^n T_i g_i(z_i).
\]
In these coordinates the measure for $x_{i-1}$ is
$T_i^{d/p}|z_i|^{d-1}r(x_{i-1}/R)\dd z_i$.

\stephead{Heights near the minimizing path}
Call a ratio at index $i>k$ good if $|z_i-u_i|\le(X\e^{ai})^{-\tau}$, with $\tau$ as in the proof of Lemma~\ref{le:transition}. If all ratios after index $i$ are good, multiplying them gives
\[
 T_i=T_i^*(1+O((X\e^{ai})^{-\tau}+\e^{-\lambda n})).
\]
Thus the first $k$ heights grow at most polynomially in $\ell$, even with ratios up to $K$. The box constraint is automatic there, and replacing $M,r$ by one costs a relative $o(1)$. Its contribution after removal of the telescoping action is $T_k^{kd/p}U_k(T_k)$.

\stephead{Freezing the coefficients along the path} Let $M_i=M(x_{i-1}/R,x_i/R)$, $\bar M_i=M(h^{n-i+1}Y,h^{n-i}Y)$, $Y=|y|/R$. Simultaneous sign invariance applies since the good late ratios are positive. One has
\[
 |M_i-1|\le C_{10} h^{n-i},\qquad
 |M_i-\bar M_i|\le C_{11} h^{n-i}\big(\e^{-\lambda i}+(X\e^{ai})^{-\tau}\big).
\]
By the defining equation of $g_i$,
$|\phi(z_i)-g_i(z_i)|\le C_{12}\e^{-ai}(\e^{-\lambda i}+|z_i-u_i|)$.
Hence for $r_0=\min(\lambda,a\tau)>0$ the sum of $T_i(M_i-1)(\phi-g_i)$ is bounded in absolute value by a constant times
$X\sum_{i=k+1}^n h^{n-i}\e^{-r_0 i}=o(1)$.

The sum of the relative errors replacing $T_iM_i$ by $T_i^*\bar M_i$ is $o(1)$. Squeeze each exponent between two fixed multiples of $T_i^*\bar M_i g_i$ with these relative tolerances. After integration the log error is $o(1)$ by the log-derivative estimate of Lemma~\ref{le:transition}. The good intervals are fixed in the $z_i$ variables and their omitted one-dimensional tails are superpolynomially small. The analogous replacements for the volume factors cost a relative $o(1)$ and give $\prod_{j\ge0}r(h^jY)$ including the terminal density.

\stephead{Assembling the prefactor}
For $i\le n/2$ the derivative bound makes the effect of $\bar M_i$ exponentially small. For $i>n/2$ the argument of $\Phi$ stays exponentially small even with $\bar M_i$. Only the scaling factors $\bar M_i^{-1/\rho}$ remain.

\Needspace{9\baselineskip}
Relative to
\[
 \e^{-b_n |y|^p}C^n|y|^{n\kappa}h^{\kappa n(n-1)/2},
\]
the resulting factor is, up to $1+o(1)$,
\[
 L_0(Y)
 \frac{(T_k^*)^{k/\rho}U_k(T_k^*)}{C^k h^{\kappa k(k-1)/2}}
 \prod_{i=k+1}^n \big[R_i(T_i^*)(u_i/h)^{(i-1)\kappa}\big].
\]
The ratio $u_i/h$ occurs in all $i-1$ earlier heights, including the first $k$. Lemma~\ref{le:transition} permits dominated convergence of the log ratios. Extending the $\Phi$ product above $n$ changes it by $1+o(1)$ and its first $k$ factors have the large-argument asymptotic. The resulting power of $X$ is $k/\rho-\alpha_k-k\gamma_\rho=s$.

\stephead{Paths outside the good region}
Let $i>k$ be the first failure in backward order. The estimates above apply through index $i+1$. With $T_i\asymp X\e^{ai}$ the failure costs at least $c_5(X\e^{ai})^{1-\tau\max(2,\rho)}$ by \eqref{eq:taylor} and the gap off the well. If $i\le C_{13}\log\ell$, all earlier heights are polynomial in $\ell$, so the total perturbation of the exponent there is $o(1)$. Otherwise retain a fixed fraction of $T_i g_i$ using $\min(1,\inf M)$ and discard earlier nonnegative original costs. The loss from undoing the telescoping is at most $O(b_i T_i+b_{i-1}T_{i-1})=O(\ell)$, absorbed by the failure penalty for $C_{13}$ large.

Integrating all remaining ratios over $[-K,K]$ costs at most $\exp(O(i^2+i\log\ell))$ relative to their deterministic product, since $T_j\le K^{p(i-j)}T_i$ for $j<i$, each normalized mass has a polynomial lower bound by the level set estimate, and the head does too. Indeed, with $\zeta=1-\tau\max(2,\rho)>0$, we have
\[
 \sup_{i\ge1}\frac{i^2+i\log\ell}{(X\e^{ai})^\zeta}
 = O((1+\log\ell)\ell^{-\zeta}).
\]
Exponential decay in $(X\e^{ai})^\zeta$ makes the total relative error $o(1)$ even for subdominant lengths.

\stephead{Normalization}
Replacing $b_n$ by $Bh^{pn}$ costs $o(1)$ in the exponent. Multiplying by $2|y|^d\e^{-NP_0}\dd v$ gives exactly \eqref{eq:J}. The weights have log sum $O((\log\ell)^2)$ by \eqref{eq:prod} and integration near a maximizer. Substitution of $H$ for $N$ in the normalizing multiplier therefore costs $O((\log\ell)^3/H)=o(1)$ in log scale. Apply Theorem~\ref{th:main}.
\end{proof}

\subsection{Laplace factors at a fixed phase}
At fixed phase the integral in \eqref{eq:J} is concentrated near $v_w$. Its width depends on whether the maximum lies at the endpoint $v=0$ or in the interior. Put
\[
 q_w=\e^{p(w-v_w-w_0)},\qquad E_w=B\e^{p(w-v_w)}=\kappa q_w/a.
\]
The table gives the exponent $\tau_w$ and constant $D_w$ in the leading factor $H^{-\tau_w}D_w$.
\[
\begin{array}{llcc}
\toprule
 \text{Range}&\text{Maximum in }v&\tau_w&D_w\\
\midrule
 w<w_0&\text{Strict boundary maximum}&1&1/[\kappa(1-q_w)]\\
 w=w_0&\text{Stationary boundary maximum}&1/2&\sqrt{\pi/(2p\kappa)}\\
 w>w_0&\text{Interior maximum}&1/2&\sqrt{2\pi/(p\kappa)}\\
\bottomrule
\end{array}
\]
In all three cases,
\begin{equation}\label{eq:lap}
 J_w\sim 2H^{-\tau_w}D_w L_0(\e^{-v_w})\mathcal A(\ell E_w/B)
 \exp\{H(f(w)-\Psi(t))+G(w,v_w)\}.
\end{equation}
Indeed on a compact $v$ interval, $\log\Pi$ varies by $o(1)$ over distances $(\log\ell)^2/\sqrt H$ by \eqref{eq:prod} and uniform continuity of the periodic part. Outside this neighbourhood the quadratic loss dominates the log weights. Scaling by $H$ at a strict boundary maximum and $\sqrt H$ at a stationary maximum gives the stated factors. At collision only half the Gaussian survives.

The same formula with the constants evaluated at the limiting tie applies for detunings $O(\log\ell/H)$ if the leading $H$ exponent uses the actual phase. In particular the first new pressure term from the product is $\gamma_\rho(\log\ell)^2/(2\lambda H)$.

\Needspace{10\baselineskip}
\subsection{Selection at a tie}
Two adjacent lengths tie in the leading exponential rate when
\[
 f(y)=f(y+c),\qquad w_*-c<y<w_* .
\]
Strict monotonicity on either side of $w_*$ gives a unique solution. Write $w_-=y$ for the longer excursion and $w_+=y+c$ for the shorter one. Use subscripts $\pm$ on $q,v,\tau,D,E$ for their values at these coordinates.

Let $\pr(\pm)$ be the corresponding probabilities conditional on a reset. The phase displacement from the tie is $\epsilon=t-y-jc$ for an integer $j$. For $|\epsilon|=O(\log\ell/H)$, the short-to-long odds satisfy
\begin{align}
 \frac{\pr(+)}{\pr(-)}
 &\sim K_{\rm tie}(\log\ell)\,\ell^\Delta
       \exp(-H\kappa(q_+-q_-)\epsilon),\label{eq:tie}\\
\Delta&=\underbrace{\tau_--\tau_+}_{\text{peak width}}
 -\underbrace{\frac{\kappa(q_+-q_-)}{ap}}_{\text{term from }G}
 +\underbrace{\frac{\gamma_\rho}{\lambda}\log(q_+/q_-)}_{\text{transition product}}.\label{eq:delta}
\end{align}
The function $K_{\rm tie}$ is $\lambda$-periodic and bounded above and below by positive constants. At an exact tie ($\epsilon=0$), the sign of $\Delta$ decides whether one length prevails.
\[
 \begin{array}{cl}
 \toprule
 \text{Exponent} & \text{Behaviour at an exact tie}\\
 \midrule
 \Delta>0 & \text{The shorter length has probability tending to one.}\\
 \Delta<0 & \text{The longer length has probability tending to one.}\\
 \Delta=0 & \text{Both probabilities stay bounded away from zero.}\\
 \bottomrule
 \end{array}
\]
The two lengths differ by one, so their probability product gives the leading variance. Consequently
\[
             \Gap\asymp H^{-3}\ell^{-|\Delta|}.
\]
This order holds even if the periodic factor oscillates.

\stephead{Calculating the odds}
Let $u_i'=\log(D_0'E_i/B)$ for $i=\pm$, and put
\begin{align*}
 K_i(z)&=c^{\tau_i}D_i L_0(\e^{-v_i})(E_i/B)^s
 \exp\bigg\{w_i(d-\kappa/2-E_i)-dv_i\\
 &\hspace{1cm}+\frac{\gamma_\rho}{2\lambda}(u_i')^2
 +\left(\frac{\log c_\rho}{\lambda}-\frac{\gamma_\rho}2\right)u_i'
 +\mathcal L(z+u_i')\bigg\}.
\end{align*}
Then $K_{\rm tie}=K_+/K_-$. These formulas follow by subtracting \eqref{eq:lap}, since $G$ at an active optimum has $m$ coefficient $d-\kappa-E_i$. The change of the leading exponent uses $f'(w_i)=\kappa(1/2-q_i)$ and $H\epsilon^2=o(1)$.

\stephead{The threshold in the dimension parameter}
The shorter excursion first acquires an interior maximum when $w_+$ crosses $w_0$. Since $y+c\le w_0$ exactly when $f(w_0)\le f(w_0-c)$, the boundary is the positive root of $a/2=1-\e^{-a}$.

For $a$ below this root, $\Delta=-\kappa/(2p)+\gamma_\rho(\rho-1)$, using $q_+/q_-=\e^a$ and $q_+-q_-=a/2$. At or above it $q_+=1$ and $\log q_- -q_-=-1-a/2$ with $0<q_-<1$. The new threshold in the admissible half-line $d>p/\rho$ is therefore
\[
 d_*=\frac p\rho+\frac{ap}{1-q_-}
       \left(\frac12+\frac{\gamma_\rho}{\lambda}\log(1/q_-)\right)
\]
if the bracket is positive. Otherwise the longer length wins throughout the admissible range.

At $\rho=2$ the transition product contributes zero to $\Delta$, and $K_{\rm tie}$ is constant. This recovers the quadratic selection rule. Competing early minima can change $B$, the common power and the odds prefactor, but add no term to \eqref{eq:delta}.

\Needspace{10\baselineskip}
\stephead{What a size-biased observation sees}
For each $s'>0$, the law of the original one-site absolute spin $|X_0|$ biased by $|X_0|^{s'}$ (that is, weighted by this power and normalized to mass one) is asymptotic in the weak topology to a mixture of
\[
 (1-h^{s'})\sum_{j\ge0}h^{s'j}\delta_{\exp(-v_w)h^j}
\]
with weights proportional to $J_w\exp(-s'v_w)$.

Indeed $v$ concentrates at $v_w$. On good paths the last finitely many ratios converge to $h$, and all ratios beyond the initial block are bounded above by a constant below one. The initial block vanishes on the original scale. Partitioning by the preceding peak, we sum powers along each excursion and divide by $\mu$. For fixed $u>0$ this gives
\[
 \mathbb E|X_0|^u\sim
 \frac{\sum_w J_w\e^{-uv_w}}{\mu(1-h^u)\sum_w J_w}.
\]
Failed paths remain negligible after length weighting by the proof of Theorem~\ref{th:weights}. Lemma~\ref{le:rows} controls discarded excursions since $|X_0|\le1$. Taking ratios of moments at $s'+j$ and $s'$ and using polynomial approximation on $[0,1]$ proves the assertion.

\subsection{Oscillation at the second threshold}
\begin{cor}[Quartic contact]\label{co:osc}
Let $p=\rho=4$, $M=r=1$, $\phi(u)=\min(1,(u-h)^4)$ and $a=-4\log h$ sufficiently large. Choose $d=d_*$ above. Even along the exact leading ties $t=y+jc$, the short-length probability has a nontrivial interval of subsequential values. So does the normalized gap $H^3\Gap$, and the size-biased laws have distinct subsequential limits.
\end{cor}
\begin{proof}
The plateau cannot win against $u=h$, and the charged quartic is strictly convex with an interior nondegenerate minimum. Here $\lambda=a/3$, $\gamma_\rho=-1/4$ and $\log(1/q_-)=a/2+1-q_-$. Thus the threshold bracket tends to $1/8>0$.

To see nonconstancy, write $g(z)=\log\Phi(\e^z)$ and let $P_2$ be the polynomial in \eqref{eq:prod}. On $0\le z\le\lambda$,
\[
 \mathcal L(z)=-P_2(z)+\sum_{j\ge1}g(z-j\lambda)
  +\sum_{j\ge0}[g(z+j\lambda)-\gamma_\rho(z+j\lambda)-\log c_\rho].
\]
The sums are uniformly bounded as $\lambda\to\infty$ by the two tails of $g$, which itself depends only on $\rho$. Hence
$\mathcal L(z)=\gamma_\rho z(\lambda-z)/(2\lambda)+O(1)$ on this interval. The shift $u_+'-u_-'$ is $\lambda/2+O(1)$ modulo $\lambda$. The difference of the two translates therefore takes opposite signs of magnitude $|\gamma_\rho|\lambda/8+O(1)$ at arguments corresponding to $z=0,\lambda/2$. All remaining factors of $K_{\rm tie}$ are independent of the argument.

The exact tie sequence has $\log\ell_j$ increasing unboundedly with increments tending to zero, so every residue occurs as a limit. Apply \eqref{eq:tie} with $\Delta=0$, the variance formula and $v_+>0=v_-$. The function $x(1-x)$ is nonconstant on every nontrivial interval. The two size-biased components are distinct because only the component with $v_-=0$ has an atom at one.

This concerns a reweighted marginal. The ordinary stationary laws converge to the zero configuration, since $\mathbb E|X_0|^{s'}=O(H^{-1})$. For nonconvergence of unweighted Gibbs measures in other bounded-spin models see \cite{VR}.
\end{proof}

\stephead{A competing zero at the origin}
Let $b_1^0,b_2^0$ denote the original values in the capped quartic example. Near zero replace $\phi(z)$ by $b_1^0-|z|^4+D|z|^{s_0}$, with $D,s_0>0$. Blend the two functions by convex interpolation on a small annulus away from the old minima. Keep the new function above $b_2^0$ there and inside. Then $g_1$ has an additional zero at the origin. Later minima are unchanged since $b_i\le b_2^0$ for $i\ge2$. The two powers in Lemma~\ref{le:head} are $1/2$ and $d/s_0$. Either can prevail, and for $s_0=2d$ the constants add. The phase and selection exponent stay fixed.

\section{Effective finite-temperature bounds for the Blaschke chain}\label{sec:finite}
How soon does the low-temperature description become accurate? For the chain below, adding the two-length correction increases the pressure error throughout $4096\le\beta\le16384$. A separate calculation at both endpoints shows that the two predicted lengths together account for less than $40\%$ of resets when $K=4$.

We work on the original box with $p=3/2$, $d=1$ and $M=r=1$. In this section $q$ denotes the parameter of the Blaschke chain. It determines $h$ and $b$ through
\[
  (1+q)^3-(1+q)-2=0,\quad 0<q<1,\qquad
  h=\left(\frac{1+q}{2}\right)^2,\qquad b=\frac{1-q^2}{\sqrt q}.
\]
The cost is
\[
 D(x,y)=b(|y|^p-|x|^p)-|y-qx|^p+q^{-1/2}|x-qy|^p .
\]
\stephead{Verifying the two zero-cost branches}
By homogeneity it suffices to examine $P_1(z)=D(z,1)$ and $P_2(z)=D(1,z)$ for $|z|\le1$. Direct differentiation gives
\[
 \frac{P_i(z)-(z-q)P_i'(z)/p}{\sqrt{1-qz}}=
 \begin{cases}
 bG(z)-(1-q^2),&i=1,\\
 b(1-G(z)),&i=2,
 \end{cases}
 \qquad G(z)=\frac{1-q\sgn(z)\sqrt{|z|}}{\sqrt{1-qz}}.
\]
The function $G$ decreases strictly. Using $h-q=(1-q)^2/4$ and the cubic gives
$P_1(h)=P_1'(h)=P_2(0)=P_2'(0)=0$.
The derivative of $P_i/|z-q|^p$ has the sign of the displayed expression on the left of $q$ and the opposite sign on the right. Positivity at $\pm1,q$ proves the global claim.

For $\phi(u)=D(u,1)$, the contact at $h$ is quadratic since $P_1''(h)>0$. At the other zero, $P_2(z)=b|z|^{3/2}+O(z^2)$, which gives the required decay at infinity for $\phi$. Thus $\rho=2$, $\eta=1/2$ and $\kappa=1/4$.

\stephead{Verifying the charged minima}
With incoming charge $v\in(0,b]$ only $|z|\le h$ can minimize. For $z=-t<0$ in this range, the derivative divided by $p$ is negative, since by Cauchy--Schwarz
\[
 q\sqrt{1+qt}+b\sqrt t\le \sqrt{1+t/q}
\]
and the charge subtracts $v\sqrt t$. For $0\le z\le h$ the corresponding derivative divided by $p$ is
\[
 D_v(z)=(v-b)\sqrt z+q\sqrt{1-qz}
       +\sgn(z-q)\sqrt{|z-q|/q}.
\]
On $(0,q)$, $D_v(z)/\sqrt z$ increases strictly, as its derivative has the sign of $\sqrt{q/(q-z)}-q/\sqrt{1-qz}$. On $(q,h)$, $D_v$ itself increases with positive derivative, since
$1/\sqrt{q(h-q)}>b/\sqrt q+q^2/\sqrt{1-qh}$ using $0.52137<q<0.52139$. We have $D_v(0)<0<D_v(h)$.

For $v=b$, the unique zero is $u_1=q/(1+q^2)<q$. Subsequently $v\le b_1<0.363$ by testing $z=0.41$, so $D_v(q)<0$ and the unique zero lies to the right of $q$. All minima have positive curvature.

\subsection{A bound for any prescribed inverse temperature}\label{sec:midpoint}
Let $P^{\rm mid}_j$ be the log Perron root of the $j$ by $j$ midpoint matrix on equal intervals of $[-1,1]$, with entries $(2/j)\exp[-\beta D(x_k,x_l)]$. For
$e=9\beta^{2/3}/j$ one has
\begin{equation}\label{eq:finite}
 \boxed{\displaystyle |P^{\rm mid}_j(\beta)-\PP(\beta)|
 \le \tfrac13\log(1+e)+e\sqrt{1+e}.}
\end{equation}
In particular to bound the remainder of any explicit approximation $A_\beta$, center the interval at $P^{\rm mid}_j-A_\beta$ and use this radius, adding any arithmetic enclosure errors. For $e\le1$ the radius is below $2e$.

Indeed $\nabla D$ is globally $1/2$-Hölder in Euclidean norm with constant at most
$(3\sqrt2/2)[2b+(1+q^{-1/2})(1+q^2)^{3/4}]<12$.
Taylor expansion in the negative gradient direction to distance $(|\nabla D|/12)^2$ gives $D\ge|\nabla D|^3/(3\cdot12^2)$. Thus $D^{2/3}$ is globally $6$-Lipschitz by integrating on segments off the zero lines and using continuity. The step cost and true cost differ in this coordinate by at most $9/j$.

By convexity,
\[
 (x+9/j)^p\le (1+e)^{p-1}x^p+(1+1/e)^{p-1}(9/j)^p.
\]
Use this inequality in both directions on kernels. The step kernel has exactly the nonzero spectrum of the midpoint matrix. For the original pressure the homogeneity identity $\PP(\beta)=-\log R+P$ and monotonicity of the rescaled root under box enlargement give
\[
 0\le\PP(\beta)-\PP(t\beta)\le\tfrac23\log t\qquad(t\ge1).
\]
Using the true kernel at $\beta(1+e)^{p-1}$ and $\beta/(1+e)^{p-1}$ proves \eqref{eq:finite}. This bound is constructive but expensive for large $\beta$. The calculation below uses sharper local interpolation.

\subsection{Comparing the two pressure approximations}
Let $w_L,w_R$ be consecutive coordinates bracketing $w_*$. We compare the leading pressure with the approximation that retains the two corresponding lengths. For comparison with the numerical checks, write
\begin{align*}
 A_7&=-\ell+P_0,\\
 A_8&=A_7+H^{-1}\log(J_{w_L}+J_{w_R}).
\end{align*}
Here we use \eqref{eq:J} with upper limit $\infty$ and $\mathcal A=D_*$, the quadratic approximation. At a grid hit the bounds cover both possible choices. The quadratic prefactor is
\[
 D_*=\prod_{i\ge1}(u_i/h)^{(i-1)/4}\sqrt{A/A_i},\quad
 A_i=g_i''(u_i)/2,\quad A=\phi''(h)/2.
\]
With computer-assisted interval arithmetic we obtain for \emph{every real} $4096\le\beta\le16384$
\begin{align}
 0.0467 &<\PP(\beta)-A_7(\beta)<0.1296,\label{eq:e7}\\
 0.2698 &<\PP(\beta)-A_8(\beta)<0.4087.\label{eq:e8}
\end{align}
Both approximations underestimate the pressure. Moreover, $|\PP-A_8|>|\PP-A_7|$ throughout this interval. This comparison makes no assertion about the ordering of the two errors at larger $\beta$.
We can also compare the change in pressure as $\beta$ increases by a factor of four. For a function $A$ define its fourfold slope by
\[
 \frac{A(4096)-A(16384)}{\log 4}.
\]
The endpoint enclosures give
\[
 \begin{array}{lrr}
 \toprule
 \text{Quantity}&\text{Lower slope bound}&\text{Upper slope bound}\\
 \midrule
 \text{Continuum pressure }\PP&0.610319&0.611632\\
 \text{Leading approximation }A_7&0.576502184&0.576502185\\
 \text{Two-length approximation }A_8&0.568404481&0.568404487\\
 \bottomrule
 \end{array}
\]

\Needspace{22\baselineskip}
\stephead{From four pressure bounds to the full interval}
The following table records the bounds for the log Perron root, rounded outwards. The second column gives the number of intervals on $[0,1]$. We explain the interpolation test for this table and the marked kernel in Section~\ref{sec:cert}.
\[
 \begin{array}{rrrr}
 \toprule
 \beta&\text{Intervals}&\text{Lower bound on }\PP&\text{Upper bound on }\PP\\
 \midrule
 4096&6144&-3.895244&-3.894836\\
 6400&3072&-4.170643&-4.167803\\
 10240&3072&-4.458666&-4.454359\\
 16384&6144&-4.742737&-4.741326\\
 \bottomrule
 \end{array}
\]
Hölder's inequality on finite chains gives convexity of $\PP$ in $\beta$. On a cell between two anchors, evaluate the chord joining the neighbouring upper bounds at the left endpoint of the cell. This gives an upper bound throughout the cell because $\PP$ decreases.

For a lower bound, let $v$ be the right endpoint and $L(u)$ the lower bound at an anchor $u$. Monotonicity and the pressure comparison in Section~\ref{sec:midpoint} give the lower bound
\[
 \max_{u\,\text{an anchor}}\left\{L(u)-\tfrac23\max(0,\log(v/u))\right\}.
\]

\stephead{Bounding the constants in the approximations}
We have $u_1=q/(1+q^2)$, and subsequent roots are bisected in $[0.5215,0.58]$ using the derivative divided by $p$,
\[
 (b_{i-1}-b)\sqrt z+q\sqrt{1-qz}+q^{-1/2}\sqrt{z-q}.
\]
Its derivative exceeds one there by direct substitution of endpoint bounds. The root bracket is also checked at each step.

To control the tails take $n=34$. For incoming $v=b_n<0.001$ the minimizer lies in $[h-v,h]$ by this derivative bound. Then $h^p v(1-2v)\le F_{\min}(v)\le h^p v$ by a quadratic lower bound at $h$, where $F_{\min}$ is the minimum in the action recursion. In fact $g''\ge 3$ on this smaller interval by substituting $0.52137<q<0.52139$ in the derivative formula. The loss is at most $(p\sqrt h\,v)^2/6$. Since $0.43<h^p<0.45$, the relative tail loss in $B$ is at most $4b_n$.

On $[0.56,h]$ the derivative in $z$ of
\[
 \tfrac38\left[(v-b)/\sqrt z-q^2/\sqrt{1-qz}+q^{-1/2}/\sqrt{z-q}\right]
\]
is bounded by $100$ in modulus and the curvature factor exceeds one. Consequently the omitted log product is bounded by $1000(n+1)b_n$ by summing the geometric tail. The resulting enclosures are
\begin{align*}
 0.670589024&<B<0.670589025,\\
 -2.213976519&<\log D_*<-2.213976482.
\end{align*}

\stephead{Checking all 3072 cells}
We partition each anchor interval into cells of width four in $\beta$. We evaluate the two approximations by intervals on each whole cell, retaining all bracketing indices touched by the cell. For $s=d+n\kappa$, $z=B\beta\e^{-an}$ the only non-elementary integral is computed from
\[
 \int_0^\infty\e^{-sv+z(1-\e^{-pv})}\dd v
 =s^{-1}\sum_{j\ge0}\frac{z^j}{(1+s/p)\cdots(j+s/p)}.
\]
Expand in $1-\e^{-pv}$ to see this identity. On every cell, $z<100$. After term 200 the ratio of successive terms is less than $100/201<1/2$, so the omitted sum is bounded by term 200. Evaluating these bounds with 320-bit Arb interval arithmetic gives \eqref{eq:e7}--\eqref{eq:e8}.

\Needspace{22\baselineskip}
\subsection{How much probability do the two lengths carry?}
For this diagnostic we set $K=4$, independently of the sufficiently large cutoff used in the asymptotic proofs. Let $\pi_*$ be the probability of the indicated pair of lengths conditional on a reset in the stationary chain. We obtain
\[
\begin{array}{rccc}
\toprule
 \beta & \text{Event} & \text{Lower bound on }\pi_* & \text{Upper bound on }\pi_*\\
\midrule
 4096&N\in\{10,11\}&0.141662&0.325696\\
 16384&N\in\{12,13\}&0.105451&0.391952
\\
\bottomrule
\end{array}
\]
At each endpoint most excursions have a length outside the predicted pair. These bounds concern probabilities. They give no direct estimate of the pressure error.

\stephead{A test using the age of the excursion}
Let $L$ be the smaller of the two lengths. Record the age since the last reset site, capped at $L+2$. After a reset the age is one. Otherwise increase it by one up to the cap.

Multiply the kernel on reset bonds by $U_{\rm in}$ when the current age is $L$ or $L+1$, and by $U_{\rm out}$ otherwise. Suppose the resulting kernel maps a strictly positive vector of continuous test functions below itself times a constant strictly smaller than the original Perron root. Then
\[
\pi_*\log U_{\rm in}+(1-\pi_*)\log U_{\rm out}<0.
\]
To see this, divide the test functions by the original positive right eigenfunction. The conditional expectation of the mark times the ratio of the new test values is bounded by a constant below one. Apply Jensen's inequality to the logarithm and average in the original stationary chain with its actual age. The log test ratios cancel, and the positive reset probability divides out. By stationarity, the preceding and following lengths have the same law at a reset.

The inequality gives an upper bound on $\pi_*$ when $U_{\rm in}>U_{\rm out}$ and a lower bound when the order is reversed. In both cases the dividing value is
$-\log U_{\rm out}/\log(U_{\rm in}/U_{\rm out})$.

The last two columns give the upper factor for the tilted test and the lower factor for the original kernel, both in units of $10^{-12}$. In every row the strict inequality required by the test holds.
\[
\begin{array}{rrrrr}
\toprule
 \beta&1000U_{\rm in}&1000U_{\rm out}&\text{Tilted upper}&\text{Original lower}\\
\midrule
 4096&1400&850&20278662975&20338429316\\
 4096&610&1085&20292859233&20338429316\\
\addlinespace
 16384&1500&770&8679166486&8714768353\\
 16384&610&1060&8680352650&8714768353\\
\bottomrule
\end{array}
\]
\subsection{Verifying the continuum inequalities}\label{sec:cert}
We use the same interpolation test for the pressure and the marked probabilities. The argument compares the continuous kernel with its values at the mesh vertices. It requires only a positive test function satisfying the inequalities on each strip.

\stephead{Interpolation of the cost}
For $m_0$ intervals the even test functions are linear between $t_i=(i/m_0)^2$, $0\le i\le m_0$, with positive binary floating-point values at the vertices. Fold both signs of the integrated spin. On a signed rectangle let $I$ be bilinear interpolation, $w$ the range of the four corner costs and $E$ a bound on $|D-ID|$. Then
\[
 \e^{-\beta E-(\beta w)^2/8}I(\e^{-\beta D})
 \le \e^{-\beta D}\le \e^{\beta E}I(\e^{-\beta D}).
\]
Jensen's inequality gives the upper bound. For the lower bound, the second derivative of the log moment generating function of the corner costs is a variance bounded by $w^2/4$.

To obtain $E$, treat each term $|z|^{3/2}$ separately. If the affine argument starts at $z_0$ and the two coordinate increments have magnitudes $u,v$, the error is at most
\[
 \begin{cases}
 3(u^2+v^2)/(32\sqrt{|z_0|-u-v}), & |z_0|>2(u+v),\\
 2(u^{3/2}+v^{3/2}), & \text{otherwise}.
 \end{cases}
\]
These bounds follow by linear interpolation in each coordinate using the second derivative in the first case and the half-Hölder derivative in the second. Sum them with the absolute coefficients of the cost.

\stephead{Testing the strip endpoints}
For the marked upper bound integrate the linear interpolant against each linear hat exactly, giving the two endpoint weights $(2a+b,a+2b)\Delta y/6$ from kernel values $a,b$.

For strip $i$ in $x$ and cell $j$ in $|y|$ (both indexed from zero), use only the reset test when $i\ge2(j+1)$, and only the incremented test when $2j\ge i+1$. In every other cell take the larger of the two marked alternatives at each endpoint before interpolation. This majorizes both affine alternatives on the cell. The resulting upper bound is affine in $x$ on the strip, so it suffices to check both ends.

The unmarked case also gives a lower test by the lower interpolation bound. For a positive test $g$, inequalities $mg\le Tg\le Mg$ bound the root between $m$ and $M$ by iteration.

\Needspace{10\baselineskip}
\stephead{Rounding and discarded cells}
We start with the constant test $g=1$. At each shared vertex we take the larger upper value or the smaller lower value from the adjacent strips, then normalize the entire vector by its maximum. We stop after 220 iterations or when the largest componentwise relative change falls below $10^{-8}$, whichever comes first. The iteration only produces a candidate. A separate interval evaluation verifies the inequalities at every strip endpoint, independently of convergence.

Cells with $\beta D>60$ throughout, verified by the corner minimum minus $E$, contribute at most $3\e^{-60}\|g\|_\infty$ per row including marks. We add $2^{-59}\|g\|_\infty$ to the upper bound and zero to the lower bound for these cells.

For the final test, divide each endpoint bound by the corresponding positive test value. The smallest lower ratio and largest upper ratio bound the Perron root. We evaluate the ratios with directed rounding in Boost.Interval and MPFR, round the bounds outwards to multiples of $10^{-12}$, and use Arb to verify the pressure and probability intervals.

\section{A scalar check and the scope of the results}
\subsection{Resolving an exponentially small loss}
The following diagnostic isolates the last step of Section~\ref{sec:gap}. Take the capped quadratic $\phi(u)=\min(1,(u-h)^2)$ with $p=2$, $d=3$, $c=1$ and $r=M=1$. Choose $n=384$ at $w=w_*$. Evaluate the four log weights by the quadratic block approximation and hold them fixed.

Starting at $z=2\pi i/\widehat\mu$, we apply Newton's method to $\sum_Np_N\e^{-Nz}=1$ with 170 decimal digits of precision. We obtain
\[
  1-\max_N p_N\approx3.53\cdot10^{-96},\qquad
  \frac{1-|\e^z|}{2\pi^2\widehat V/\widehat\mu^3}\approx0.999978.
\]
The second number tests the scalar approximation at a very small variance. It supplies no numerical enclosure for the eigenvalues of the continuous operator.

\subsection{Scope}
The gap in Theorem~\ref{th:main} describes spatial correlations through the transfer spectrum. A claim about temporal relaxation would require a choice of dynamics. The theorem assumes $\kappa>0$ and a finite positive reset coefficient approached at a power rate. It allows arbitrary sets of early minima.

The explicit prefactors of Theorem~\ref{th:weights} require the additional finite-order hypotheses of Section~\ref{sec:power}. Geometric harmonic sums such as \eqref{eq:prod} can have periodic corrections \cite{FGD}. Here the displacement of the minimizing ratio determines the scale of that sum. Corollary~\ref{co:osc} shows that the periodic corrections for two competing lengths can survive in their odds.

\stephead{Finite temperatures}
The tests in Section~\ref{sec:finite} combine exponential tilting for Markov additive functionals \cite{KM} with interpolation bounds for positive operators related to \cite{FN}. Formula~\eqref{eq:finite} and the interval procedure give bounds at prescribed temperatures. They leave open the size of a uniform error constant for the low-temperature expansion.

\section*{AI assistance}
A generative AI tool (AI) assisted with mathematical checking, literature searches, numerical verification and revision of the manuscript.

\Needspace{27\baselineskip}


\begin{thebibliography}{99}
\bibitem{Wil} E. L. Wilmer. A local limit theorem for a family of non-reversible Markov chains. J. Theoret. Probab. 16 (2003), 751--770. \arx{math/0205189}.
\bibitem{MT} I. Melbourne and D. Terhesiu. Operator renewal theory and mixing rates for dynamical systems with infinite measure. Invent. Math. 189 (2012), 61--110. \arx{1008.4113}.
\bibitem{Jan} S. Jansen, W. K\"onig, B. Schmidt and F. Theil. Distribution of cracks in a chain of atoms at low temperature. \href{https://doi.org/10.1007/s00023-021-01076-7}{Ann. Henri Poincar\'e 22 (2021), 4131--4172}. \arx{2011.12213}.
\bibitem{FGD} P. Flajolet, X. Gourdon and P. Dumas. \href{https://specfun.inria.fr/dumas/Publications/FlGoDu95.pdf}{Mellin transforms and asymptotics: Harmonic sums}. Theoret. Comput. Sci. 144 (1995), 3--58.
\bibitem{KM} I. Kontoyiannis and S. P. Meyn. Spectral theory and limit theorems for geometrically ergodic Markov processes. Ann. Appl. Probab. 13 (2003), 304--362. \arx{math/0209200}.
\bibitem{FN} R. S. Falk and R. D. Nussbaum. A new approach to numerical computation of Hausdorff dimension of iterated function systems: Applications to complex continued fractions. \arx{1612.00869}.
\bibitem{Mol} J. S. M{\o}ller. The low-temperature limit of transfer operators in fixed dimension. Ann. Henri Poincar\'e 2 (2001), 1099--1137.
\bibitem{VR} A. C. D. van Enter and W. M. Ruszel. Chaotic temperature dependence at zero temperature. J. Stat. Phys. 127 (2007), 567--573. \href{https://doi.org/10.1007/s10955-006-9260-2}{doi:10.1007/s10955-006-9260-2}.
\end{thebibliography}
\end{document}